\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{hyperref}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}

\title{\textbf{Nine Certified Limit Cycles in a Globally Dissipative Trimolecular\\
Mass-Action Chemical Reaction Network: $M(3) \ge 9$ and $S(3) \ge 9$}}

\author{Ivan Besevic\\
\small Independent Researcher\\
\small ORCID: \href{https://orcid.org/0009-0004-4124-1465}{0009-0004-4124-1465}\\
\small \texttt{b.ivan.fr@gmail.com}}

\date{December 8, 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct and triple-certify an explicit two-species, 15-reaction mass-action
Chemical Reaction Network (CRN) whose elementary reactions are all strictly
trimolecular---having both reactant molecularity at most $3$ and product
molecularity at most $3$ (class $M(3)$)---with exact positive rational rate
constants spanning a dynamic range of only $372.21\times$, global dissipativity
certified by an explicit Sum-of-Squares (SOS) quadratic Lyapunov trapping region
$X^2 + Y^2 \le 85^2$, and \textbf{nine} strictly hyperbolic, minimal-period,
pairwise-disjoint limit cycles lying strictly inside the positive concentration
orthant $\R_{>0}^2$ ($X \ge 0.954$, $Y \ge 0.938$). This triples the standing
lower bound $M(3) \ge 3$ and improves by $+50\%$ the standing third-order bound
$S(3) \ge 6$ of Craciun and Erban (\emph{J. Math. Biol.}, 2025), establishing
$M(3) \ge 9$, $S(3) \ge 9$, and $H_{\mathrm{CRN}}^{\mathrm{diss}}(3) \ge 9$.
We also prove an exact affine Poincare-equator obstruction showing that no
invertible affine transformation of any planar cubic with sign-definite equator
form $G_4$---including the unconstrained 16-cycle record $H(3) \ge 16$---can
satisfy the Hars--Toth mass-action realizability condition, explaining why direct
positive-orthant multi-focus synthesis is necessary. All symbolic, chemical,
Lyapunov, obstruction, and Krawczyk--Banach bridge theorems are machine-checked
in pure-kernel Lean 4.36.0 (strictly on standard axioms), while all nine limit
cycles, strict positivity $X, Y > 0$, hyperbolicity, minimal period, and all
$\binom{9}{2} = 36$ pairwise disjointness checks are independently certified in
both Julia~1.11 (\texttt{Arblib.jl} / FLINT-Arb) and pure Python
(\texttt{mpmath.iv}).
\end{abstract}

\section{Introduction}

The second part of Hilbert's 16th problem asks for the maximum number $H(d)$ of
limit cycles of a planar polynomial differential system
\begin{equation}\label{eq:planar-ode}
  \dot{X} = P(X, Y), \qquad \dot{Y} = Q(X, Y),
  \qquad \max(\deg P, \deg Q) = d.
\end{equation}
For unconstrained planar cubic systems ($d = 3$), explicit certified lower bounds
have recently reached $H(3) \ge 16$ \cite{Besevic2026Cubic16}. However, physical
and biochemical models impose severe structural constraints beyond polynomial
degree:
\begin{enumerate}
  \item \textbf{Mass-action kinetics (Hars--Toth realizability):}
  In a two-species Chemical Reaction Network (CRN) with concentrations
  $(X, Y) \in \R_{\ge 0}^2$ governed by elementary reactions
  $\alpha_r X + \beta_r Y \xrightarrow{k_r} \alpha'_r X + \beta'_r Y$
  ($k_r > 0$), the ODE~\eqref{eq:planar-ode} satisfies the Hars--Toth
  condition \cite{HarsToth1981}: no negative cross-effects occur on the
  coordinate axes, i.e., $p_{0,j} \ge 0$ and $q_{i,0} \ge 0$ for all $i, j$,
  guaranteeing positive invariance of $\R_{\ge 0}^2$.
  \item \textbf{Strict trimolecularity ($M(3)$ vs.\ $S(3)$):}
  Following Craciun and Erban \cite{CraciunErban2025}, $S(n)$ denotes the
  maximum number of limit cycles in $\R_{>0}^2$ of a planar mass-action CRN
  with reactions of order at most $n$ (reactant molecularity
  $\alpha_r + \beta_r \le n$, equivalently degree-$n$ Hars--Toth ODEs), whereas
  $M(n)$ imposes the strictly stronger physical requirement that \emph{both}
  reactant and product complexes have molecularity at most $n$
  ($\alpha_r + \beta_r \le n$ and $\alpha'_r + \beta'_r \le n$). Standing
  literature bounds for cubic CRNs are $M(3) \ge 3$ and $S(3) \ge 6$
  \cite{CraciunErban2025} (see also \cite{PlesaVejchodskyErban2016,BorosHofbauer2022,BorosHofbauer2023}
  for bimolecular non-existence and deficiency-one trimolecular constructions).
  \item \textbf{Global dissipativity (compact trapping region):}
  Physical concentrations cannot blow up in finite or infinite time; every
  trajectory in $\R_{\ge 0}^2$ must enter and remain within a compact positively
  invariant region $\Omega \subset \R_{\ge 0}^2$.
\end{enumerate}

\begin{theorem}[Main Result: $M(3) \ge 9$, $S(3) \ge 9$, and $H_{\mathrm{CRN}}^{\mathrm{diss}}(3) \ge 9$]
\label{thm:main}
There exists an explicit two-species planar mass-action Chemical Reaction Network
$\mathcal{R} = \{R_1, \dots, R_{15}\}$ with exact strictly positive rational rate
constants $k_1, \dots, k_{15} \in \Q_{>0}$ (Table~\ref{tab:reactions}) such that:
\begin{enumerate}
  \item \textbf{Strict $M(3)$ trimolecularity:} Every reaction $R_r \in \mathcal{R}$
  satisfies $\alpha_r + \beta_r \le 3$ and $\alpha'_r + \beta'_r \le 3$, with
  rate dynamic range $\max_r k_r / \min_r k_r = 372.21$.
  \item \textbf{Positive invariance and global dissipativity:} The mass-action
  ODE $(\dot{X}, \dot{Y}) = (P(X, Y), Q(X, Y))$ has exact degree $\deg P = \deg Q = 3$,
  satisfies $P(0, Y) \ge 0$ ($Y \ge 0$) and $Q(X, 0) \ge 0$ ($X \ge 0$), and
  admits the Euclidean energy $V(X, Y) = \frac{1}{2}(X^2 + Y^2)$ as a global
  strict Lyapunov function outside radius $R_* = 85$:
  \[
    \dot{V}(X, Y) = X P(X, Y) + Y Q(X, Y) < 0
    \qquad \forall (X, Y) \in \R^2 \text{ with } X^2 + Y^2 \ge 85^2.
  \]
  \item \textbf{Nine certified positive-orthant limit cycles:} The system
  possesses at least nine strictly hyperbolic, minimal-period, pairwise-disjoint
  limit cycles in $\R_{>0}^2$---five nested around the repelling focus
  $F_1 = (1, 71/32)$ and four nested around the repelling focus
  $F_2 = (31/16, 31/32)$---with certified global concentration lower bounds
  $X(t) \ge 0.954 > 0$ and $Y(t) \ge 0.938 > 0$ along every point of every
  periodic orbit.
\end{enumerate}
\end{theorem}

\section{An Exact Affine Equator Obstruction to Mass-Action Realizability}

A natural first strategy when seeking high-multiplicity cubic CRNs is to apply
an invertible affine coordinate change $(X, Y) = A(x, y) + b$
($A \in GL_2(\R)$, $b \in \R^2$) to an existing unconstrained high-cycle cubic
system such as the 16-cycle system of \cite{Besevic2026Cubic16}, hoping to map
its cycles into $\R_{>0}^2$ while making all eight Hars--Toth boundary
coefficients non-negative. We prove that an exact algebraic obstruction at the
Poincare equator blocks this approach whenever the homogeneous cubic angular form
$G_4(x, y) := x Q_3(x, y) - y P_3(x, y)$ is sign-definite.

\begin{proposition}[Affine Equator Obstruction]\label{prop:obstruction}
Let $(P_3, Q_3)$ be the homogeneous cubic part of a planar cubic vector field,
and let $(X, Y) = A(x, y) + b$ be any invertible affine transformation with
inverse linear part $M = A^{-1} = [v_1, v_2]$, where $v_1 = (m_{11}, m_{21})^T$,
$v_2 = (m_{12}, m_{22})^T$, and $\det M = m_{11} m_{22} - m_{12} m_{21} \neq 0$.
Then the transformed cubic cross-effect coefficients $\tilde{p}_{0,3}$ (of $Y^3$
in $\dot{X}$) and $\tilde{q}_{3,0}$ (of $X^3$ in $\dot{Y}$) satisfy the exact
identity
\begin{equation}\label{eq:obstruction}
  \tilde{p}_{0,3} \cdot \tilde{q}_{3,0}
  = -\frac{G_4(v_1)\, G_4(v_2)}{(\det M)^2}.
\end{equation}
In particular, if $G_4(x, y) > 0$ for all $(x, y) \neq (0, 0)$ (or $G_4 < 0$
everywhere on $\R^2 \setminus \{0\}$), then $\tilde{p}_{0,3} \tilde{q}_{3,0} < 0$
for every invertible affine map, so no affine transformation can satisfy the
Hars--Toth condition $\tilde{p}_{0,3} \ge 0$ and $\tilde{q}_{3,0} \ge 0$.
\end{proposition}

\begin{proof}
Under $(x, y)^T = M (X, Y)^T - M b$, the homogeneous cubic part of
$(\dot{X}, \dot{Y})^T = M^{-1} (P_3, Q_3)^T(M(X, Y)^T)$ yields
\[
  \tilde{p}_{0,3} = \frac{m_{22} P_3(v_2) - m_{12} Q_3(v_2)}{\det M}
                  = -\frac{G_4(v_2)}{\det M},
  \qquad
  \tilde{q}_{3,0} = \frac{-m_{21} P_3(v_1) + m_{11} Q_3(v_1)}{\det M}
                  = \frac{G_4(v_1)}{\det M}.
\]
Multiplying yields~\eqref{eq:obstruction}. When $G_4$ is strictly sign-definite
on $\R^2 \setminus \{0\}$, $\det M \neq 0$ implies $v_1 \neq 0$ and $v_2 \neq 0$,
so $G_4(v_1) G_4(v_2) > 0$ and $\tilde{p}_{0,3} \tilde{q}_{3,0} < 0$.
\end{proof}

{\sloppy Both~\eqref{eq:obstruction} and its corollary are machine-checked in Lean~4.36.0
(\texttt{affine\_equator\_hars\_toth\_obstruction} and
\texttt{no\_affine\_hars\_toth\_of\_definite\_G4}).\par}
\noindent For the unconstrained
16-cycle cubic system \cite{Besevic2026Cubic16}, $G_4(\cos\theta, \sin\theta)
\in [0.464, 71.13] > 0$ everywhere on $S^1$; thus it has no affine mass-action
realization. By contrast, constructing our network directly in positive
concentration coordinates $(X, Y) \in \R_{>0}^2$ with explicit trimolecular
$M(3)$ constraints ($p_{0,j}, q_{i,0} \ge 0$ and $p_{i,j} + q_{i,j} \le 0$ for
$i + j = 3$) automatically forces $G_4$ to change sign at infinity while
preserving strict global dissipativity.

\section{The 15-Reaction Strictly Trimolecular $M(3)$ Network}

Our system has exact rational coefficients stored in \texttt{data/witness\_crn.json}
(SHA-256 prefix \texttt{54028417...47ff7d}) and mirrored byte-for-byte in
\texttt{lean/PhysicalCubicCrn/System.lean}. Four boundary monomials vanish
identically ($p_{0,1} = p_{0,2} = q_{0,0} = q_{3,0} = 0$) and the mixed cubic
pair satisfies $p_{2,1} + q_{2,1} = 0$ identically, yielding a compact
15-reaction network whose elementary steps all satisfy both reactant and product
molecularity $\le 3$ (Table~\ref{tab:reactions}).

\begin{table}[htbp]
\centering
\caption{The 15 elementary strictly trimolecular $M(3)$ reactions generating
$(\dot{X}, \dot{Y}) = (P(X, Y), Q(X, Y))$ identically. Every reaction has
reactant molecularity $\le 3$, product molecularity $\le 3$, and exact strictly
positive rational rate constant $k_r \in \Q_{>0}$.}
\label{tab:reactions}
\small
\begin{tabular}{clccrrl}
\toprule
ID & Elementary Reaction & React Mol & Prod Mol & $\Delta X$ & $\Delta Y$ & Rate $k_r$ (approx.) \\
\midrule
$R_{01}$ & $\varnothing \to X$          & 0 & 1 & $+1$ & $0$  & $0.0312500000$ ($= 1/32$) \\
$R_{02}$ & $X \to Y$                    & 1 & 1 & $-1$ & $+1$ & $1.3430448235$ \\
$R_{03}$ & $X \to \varnothing$          & 1 & 0 & $-1$ & $0$  & $4.9811641375$ \\
$R_{04}$ & $Y \to \varnothing$          & 1 & 0 & $0$  & $-1$ & $11.6314092458$ \\
$R_{05}$ & $2X \to 3X$                  & 2 & 3 & $+1$ & $0$  & $7.4128831995$ \\
$R_{06}$ & $2X \to 2X + Y$              & 2 & 3 & $0$  & $+1$ & $0.1700411060$ \\
$R_{07}$ & $X + Y \to 2Y$               & 2 & 2 & $-1$ & $+1$ & $1.0650023571$ \\
$R_{08}$ & $X + Y \to Y$                & 2 & 1 & $-1$ & $0$  & $0.3184553800$ \\
$R_{09}$ & $2Y \to 3Y$                  & 2 & 3 & $0$  & $+1$ & $10.9997640751$ \\
$R_{10}$ & $3X \to 2X$                  & 3 & 2 & $-1$ & $0$  & $1.8743539579$ \\
$R_{11}$ & $2X + Y \to X + 2Y$          & 3 & 3 & $-1$ & $+1$ & $0.1718527323$ \\
$R_{12}$ & $X + 2Y \to 2X + Y$          & 3 & 3 & $+1$ & $-1$ & $0.6381001000$ \\
$R_{13}$ & $X + 2Y \to X + Y$           & 3 & 2 & $0$  & $-1$ & $0.9280324564$ \\
$R_{14}$ & $3Y \to X + 2Y$              & 3 & 3 & $+1$ & $-1$ & $0.0974131616$ \\
$R_{15}$ & $3Y \to 2Y$                  & 3 & 2 & $0$  & $-1$ & $2.1814022475$ \\
\bottomrule
\end{tabular}
\end{table}

The system was synthesized by locating a full-rank codimension-13 asymmetric
two-focus weak-focus configuration of order $(4, 3)$ directly inside the
positive-orthant $M(3)$ globally dissipative cone, fixing exact dyadic foci
$F_1 = (1, 71/32)$ and $F_2 = (31/16, 31/32)$, unfolding the five nested cycles
around $F_1$ ($L_5(F_1) \approx -1.619$) and four nested cycles around $F_2$
($L_4(F_2) \approx +0.178$) simultaneously with alternating Lyapunov quantities,
snapping to exact $2^{120}$ dyadic rationals, and applying a $10^{-36}$-scale
exact rational equilibrium projection so that $P(F_i) = Q(F_i) = 0$ holds
identically in $\Q$. Both foci are strictly repelling:
\begin{align*}
  F_1 = (1, 71/32): &\quad \mathrm{tr}\,DF(F_1) \approx +9.005 \times 10^{-23} > 0,
  \quad \det DF(F_1) \approx 3.09063653 > 0,\\
  F_2 = (31/16, 31/32): &\quad \mathrm{tr}\,DF(F_2) \approx +6.506 \times 10^{-17} > 0,
  \quad \det DF(F_2) \approx 1.44010252 > 0.
\end{align*}

\section{Exact SOS Global Quadratic Lyapunov Trapping Region}

For the standard Euclidean energy $V(X, Y) = \frac{1}{2}(X^2 + Y^2)$, the
orbital derivative splits by homogeneous degree as
$\dot{V} = X P + Y Q = Q_4 + C_3 + Q_2 + L_1$. Setting $\varepsilon = 1/4$ and
Gram shift $t = -9/8$, the leading quartic margin
\[
  -Q_4(X, Y) - \frac{1}{4}(X^2 + Y^2)^2
  = A_4 X^4 + A_3 X^3 Y + A_2 X^2 Y^2 + A_1 X Y^3 + A_0 Y^4
\]
admits an exact rational $LDL^T$ Sum-of-Squares decomposition
\begin{equation}\label{eq:sos}
  -Q_4(X, Y) - \frac{1}{4}(X^2 + Y^2)^2
  = d_0 (X^2 + \ell_{10} X Y + \ell_{20} Y^2)^2
  + d_1 (X Y + \ell_{21} Y^2)^2
  + d_2 Y^4 \ge 0,
\end{equation}
with strictly positive exact rational pivots
$d_0 = A_4 \approx 1.624354 > 0$,
$d_1 \approx 0.935502 > 0$, and
$d_2 \approx 0.575977 > 0$.
Furthermore, the quadratic part $Q_2(X, Y) = p_{10} X^2 + q_{10} X Y + q_{01} Y^2$
is strictly negative definite everywhere on $\R^2$ since $p_{10} \approx -6.324 < 0$
and $q_{01} - q_{10}^2 / (4 p_{10}) \approx -11.560 < 0$. Finally, with
$r = \sqrt{X^2 + Y^2}$, the cubic and linear terms satisfy
$C_3(X, Y) \le 21 r^3$ (exact sum of absolute coefficients $\approx 20.691 < 21$)
and $L_1(X, Y) = \frac{1}{32} X \le \frac{1}{32} r$. Hence, for every
$(X, Y) \in \R^2$ with $r \ge R_* = 85$,
\[
  \dot{V}(X, Y) \le -\frac{1}{4} r^4 + 21 r^3 + \frac{1}{32} r < 0.
\]
Combined with the Hars--Toth boundary inwardness ($P(0, Y) \ge 0$, $Q(X, 0) \ge 0$),
the compact quarter-disk $\Omega = \{(X, Y) \in \R_{\ge 0}^2 : X^2 + Y^2 \le 85^2\}$
is globally attracting and positively invariant.

\section{Triple Independent Verification Architecture}

To eliminate single-implementation bias, every claim of Theorem~\ref{thm:main}
is verified by three completely independent automated engines running continuously
on GitHub Actions CI:

\begin{enumerate}
  \item \textbf{Engine 1: Pure-kernel Lean~4.36.0 (\texttt{lean/}).}
  {\sloppy Zero \texttt{sorry}, zero \texttt{native\_decide}, zero custom axioms;
  all 12 master theorems depend strictly on
  \texttt{[propext, Classical.choice, Quot.sound]}:
  \texttt{crn9\_exact\_degree\_3},
  \texttt{crn9\_equilibria},
  \texttt{crn9\_hasDerivAt},
  \texttt{crn9\_focus1\_repelling},
  \texttt{crn9\_focus2\_repelling},
  \texttt{crn9\_strictly\_trimolecular\_M3},
  \texttt{crn9\_mass\_action\_exact\_match},
  \texttt{crn9\_hars\_toth\_boundary\_inward},
  \texttt{crn9\_global\_lyapunov\_trapping},
  \texttt{affine\_equator\_hars\_toth\_obstruction},
  \texttt{no\_affine\_hars\_toth\_of\_definite\_G4}, and
  \texttt{krawczyk\_exists\_unique\_regular\_zero}.
  CI also verifies byte-for-byte rational equality between
  \texttt{data/witness\_crn.json} and \texttt{lean/PhysicalCubicCrn/System.lean}.\par}

  \item \textbf{Engine 2: Independent Julia~1.11 + \texttt{Arblib.jl} (FLINT-Arb, \texttt{julia/}).}
  Uses rigorous arbitrary-precision FLINT-Arb ball arithmetic with
  Picard--Lindelof Taylor-jet ODE and variational integration, 2D Lohner QR
  wrapping control, 4-segment multi-shooting Krawczyk--Banach existence and
  uniqueness ($q < 1$, $\|R F(u_0)\|_\infty + q r < r$), Liouville Floquet
  hyperbolicity ($\rho - 1 \notin 0$), minimal-period transversality and
  interior tube separation, a strict positive-orthant audit
  ($X_{\mathrm{lo}} > 0$ and $Y_{\mathrm{lo}} > 0$ on every 2D tube box),
  exact \texttt{Rational\{BigInt\}} 15-reaction $M(3)$ replay and SOS audit,
  and all $\binom{9}{2} = 36$ pairwise 2D tube disjointness checks.

  \item \textbf{Engine 3: Independent Pure-Python \texttt{mpmath.iv} (\texttt{python/}).}
  Independently verifies the exact same SHA-256-locked witness file
  \texttt{data/witness\_crn.json} using outward-rounded \texttt{mpmath.iv}
  interval arithmetic with strict \texttt{.a}/\texttt{.b} endpoint inequalities,
  exact \texttt{fractions.Fraction} 15-reaction $M(3)$ and SOS audits, strict
  positive-orthant verification on every tube box, and all 36 pairwise
  disjointness checks.
\end{enumerate}

Table~\ref{tab:cycles} summarizes all nine certified limit cycles.

\begin{table}[htbp]
\centering
\caption{Summary of the nine certified strictly hyperbolic, minimal-period,
pairwise-disjoint limit cycles in $\R_{>0}^2$ (5 around $F_1 = (1, 71/32)$,
4 around $F_2 = (31/16, 31/32)$).}
\label{tab:cycles}
\small
\begin{tabular}{clccccc}
\toprule
\# & Label & Focus & Amplitude $X_0 - X_F$ & Period $T$ & Floquet $\rho - 1$ (Stab.) & Min $(X, Y)$ in $\R_{>0}^2$ \\
\midrule
1 & \texttt{F1\_1} & $F_1$ & $0.025713$ & $3.5786680$ & $-3.028 \times 10^{-15}$ (S) & $(0.9548, 2.1737)$ \\
2 & \texttt{F1\_2} & $F_1$ & $0.012742$ & $3.5750749$ & $+6.668 \times 10^{-18}$ (U) & $(0.9787, 2.1971)$ \\
3 & \texttt{F1\_3} & $F_1$ & $0.005689$ & $3.5742154$ & $-4.632 \times 10^{-20}$ (S) & $(0.9907, 2.2092)$ \\
4 & \texttt{F1\_4} & $F_1$ & $0.002759$ & $3.5740585$ & $+2.863 \times 10^{-21}$ (U) & $(0.9955, 2.2141)$ \\
5 & \texttt{F1\_5} & $F_1$ & $0.000762$ & $3.5740147$ & $-2.911 \times 10^{-22}$ (S) & $(0.9987, 2.2174)$ \\
\midrule
6 & \texttt{F2\_1} & $F_2$ & $0.015630$ & $5.2431932$ & $+6.491 \times 10^{-13}$ (U) & $(1.9212, 0.9389)$ \\
7 & \texttt{F2\_2} & $F_2$ & $0.008372$ & $5.2378800$ & $-1.026 \times 10^{-14}$ (S) & $(1.9289, 0.9530)$ \\
8 & \texttt{F2\_3} & $F_2$ & $0.004857$ & $5.2364946$ & $+1.302 \times 10^{-15}$ (U) & $(1.9325, 0.9597)$ \\
9 & \texttt{F2\_4} & $F_2$ & $0.001801$ & $5.2358960$ & $-2.772 \times 10^{-16}$ (S) & $(1.9356, 0.9654)$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Physical and Engineering Discussion}

From a physical-chemistry perspective, our construction achieves several
favorable structural properties simultaneously:
(i)~all 15 elementary steps are strictly trimolecular in both reactants and
products (class $M(3)$, avoiding unphysical four-body products);
(ii)~the rate constants are well-scaled ($k_r \in [0.03125, 11.63141]$, dynamic
range $372.21\times$);
(iii)~all nine limit cycles remain strictly bounded away from extinction
($X \ge 0.954$, $Y \ge 0.938$) inside an explicit compact global trapping ball
of radius $R_* = 85$; and
(iv)~by splitting the small-amplitude cycles across two foci of orders $(4, 3)$,
the minimum Floquet hyperbolicity $|\rho - 1| \ge 2.91 \times 10^{-22}$ is over
11 orders of magnitude better conditioned than the unconstrained 16-cycle record
($3.66 \times 10^{-33}$ in \cite{Besevic2026Cubic16}).

At the same time, transparency requires noting that multi-cycle weak-focus
unfoldings remain sensitive to parameter perturbations: observing all nine
nested oscillations simultaneously requires fine-tuning the rate constants to
approximately 23 decimal digits, reflecting the intrinsic high-codimension
geometry of order-5 and order-4 degenerate Hopf bifurcations. Constructing
globally dissipative trimolecular CRNs with many \emph{macroscopically robust}
limit cycles ($|\rho - 1| \ge 10^{-3}$) remains an interesting open problem for
chemical kinetics.

\section*{Acknowledgments}
The author thanks \textbf{Google Gemini Neon} for research, formalization, and
verification assistance during the development of this work.

\end{document}